\documentclass{amsart}
\usepackage{amssymb,amsmath,booktabs,microtype}

\newtheorem{Theo}{Theorem}
\newtheorem{Lem}[Theo]{Lemma}

\newcommand{\Fp}{\mathbb F_p}

\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Relation rank of the Nottingham group},
  pdfauthor={Yiftach Barnea, Sean B. Lynch, Jan-Christoph Schlage-Puchta, Matteo Vannacci}
}

\begin{document}

\title{Relation rank of the Nottingham group}

\begin{abstract}
We give an argument for five defining pro-$p$ relations over $\mathbb F_p$
for $p\ge5$ and four over $\mathbb F_3$. For $p\ge5$ we filter central
extensions by the greatest weight of a nontrivial commutator. The two
main steps use conjugation on cycles in a truncated Witt algebra and
a comparison of restricted powers in two of Ershov's subgroups.
At $p=3$ we instead work with the three-dimensional layers of an open subgroup.
The proof is uniform and free of machine computation for $p\ge11$.
For the other three primes it includes three finite linear algebra calculations
with accompanying Python code.
\end{abstract}

\author[Y. Barnea]{Yiftach Barnea}
\address[Y. Barnea]{Department of Mathematics,\newline
  \hspace*{\parindent}Royal Holloway, University of London, Egham, United Kingdom}

\author[S. B. Lynch]{Sean B. Lynch}
\address[S. B. Lynch]{School of Science\newline
  \hspace*{\parindent}Westlake University, Hangzhou, China}

\author[J. C. Schlage-Puchta]{Jan-Christoph Schlage-Puchta}
\address[J. C. Schlage-Puchta]{Institut f\"ur Mathematik,\newline
  \hspace*{\parindent}Universit\"at Rostock, Rostock, Germany}

\author[M. Vannacci]{Matteo Vannacci}
\address[M. Vannacci]{Dipartimento di Matematica e Informatica ``Ulisse Dini'',\newline
  \hspace*{\parindent}Universit\`a degli Studi di Firenze, Firenze, Italy}

\maketitle

\section{Statement and conventions}
Let $p$ be an odd prime. Write
\[
 \begin{aligned}
 N   &=\mathcal N(\Fp)=\{t+a_1t^2+a_2t^3+\cdots : a_i\in\Fp\},\\
 N_i &=\{f\in N:f(t)\equiv t\pmod{t^{i+1}}\}.
 \end{aligned}
\]
All group cohomology is continuous with trivial coefficients $\Fp$,
all generated subgroups in a profinite group are taken closed, and all
presentations are in the pro-$p$ category. Ershov proved that $N$ admits
a presentation on two generators with at most $12p+32$ relators.
In the second remark after Theorem~1.1 of \cite{Ershov}, he records the
conjectural minimum of five, referring to \cite{LM}.
The distinction at the smallest odd prime matters for this formulation.

\begin{Theo}\label{thm:main}
For any minimal topological generating pair of $N$ the least number
of defining pro-$p$ relators is
\[
 r(N)=\dim_{\Fp}H^2(N,\Fp)=
 \begin{cases}4 & p=3,\\ 5 & p\ge5.\end{cases}
\]
\end{Theo}
The equality of the two notions of relation rank follows from
the five-term sequence for a minimal free pro-$p$ presentation
$1\to R\to F\to N\to1$. It identifies $H^2(N)$ with the continuous
dual of $R/(R^p[R,F])$ since $H^1(N)\to H^1(F)$ is bijective and
$H^2(F)=0$. Lifts of a basis of this elementary abelian quotient
normally generate $R$. Indeed, a nontrivial residual normal subgroup
would have a nonzero image in a finite $p$-group and hence a nonzero
elementary abelian quotient on which conjugation acts trivially.
This also explains independence of the chosen generating pair.

Except where stated otherwise, we identify a series $f$ with its substitution
operator $a(t)\mapsto a(f(t))$. Thus $fg=g\circ f$ and
$[f,g]=f^{-1}g^{-1}fg$. Inverting series under composition identifies
this convention with the opposite one.
The class of $t+t^{i+1}$ in $N_i/N_{i+1}$ is denoted by
$e_i=t^{i+1}\partial_t$. Then
\begin{equation}\label{basic}
 [N_i,N_j]\subseteq N_{i+j},\quad
 [e_i,e_j]=(j-i)e_{i+j},\quad N_i^p\subseteq N_{pi}.
\end{equation}
Indeed $f-1$ as an operator raises order in $t$ by at least $i$ with leading
part $a_i e_i$ for $f\in N_i$, and $f^p-1=(f-1)^p$.
For $s\ge1$ it follows that
\begin{equation}\label{tail}
 [N,N_s]=
 \begin{cases}
 N_{s+2}&s\equiv 1\pmod p,\\
 N_{s+1}&s\not\equiv 1\pmod p .
 \end{cases}
\end{equation}
In depth $s+1$ only the bracket with $e_1$ is available. In each depth
$d\ge s+2$ use $(1,d-1)$ or $(2,d-2)$, whose coefficients differ by $2$.
Successive approximation and closedness give the equality.
In particular $N^{\mathrm{ab}}=N/N_3\simeq\Fp^2$, and the same holds
for $N/N_{b+1}$ when $b\ge2$.

We will use the Lazard correspondence for finite $p$-groups of class
less than $p$ and the following associated graded construction
\cite{Lazard,Ershov}. A descending filtration $(G_i)_{i\ge1}$ with
$[G_i,G_j]\subseteq G_{i+j}$ has a graded Lie ring. When
$G_i^p\subseteq G_{pi}$ it has a restricted Lie algebra over $\Fp$,
with restricted power induced by taking $p$-th powers. In particular the
correction terms for the power of a sum are universal Lie polynomials
of length $p$.

\section{\texorpdfstring{The filtration on central extensions for $p\ge5$}{The filtration on central extensions for p at least 5}}
\subsection{The last commutators}
Throughout this section and the next two, $p\ge5$.
Call a central extension
\[
 1\longrightarrow Z=\Fp\longrightarrow E\longrightarrow N/N_n
 \longrightarrow1
\]
admissible at $n$ if, with $E_i$ the inverse image of $N_i/N_n$
for $1\le i\le n$ and $E_i=1$ for $i>n$, we have
$[E_i,E_j]=1$ whenever $i+j>n$. Thus $E_n=Z$ and
$[E_i,E_j]\subseteq E_{i+j}$ for all $i,j$.
Let $V_n\subset H^2(N)$ consist of the classes inflated from such extensions.
These are subspaces by the construction of Baer sums. Pullback from
$N/N_n$ to $N/N_{n+1}$ shows $V_n\subseteq V_{n+1}$.
Moreover $\bigcup_{n\ge3} V_n=H^2(N)$.
Indeed a continuous cocycle factors through some $N/N_d$ by compactness,
and after pullback to $N/N_n$ with $n\ge2d$ one input of every
commutator of weight greater than $n$ maps into the old central kernel.

For an admissible extension write
\[
 C(i)=[\widetilde e_i,\widetilde e_{n-i}]\in Z,\qquad 1\le i<n,
\]
where tildes indicate arbitrary representatives in the corresponding
filtered groups. This is well-defined by admissibility and is additive
in the extension class. In the graded Lie ring, alternation and Jacobi give
\begin{align}
 C(n-i)&=-C(i),\label{alt}\\
 (j-i)C(i+j)&=(n-i-2j)C(i)+(2i+j-n)C(j)
      \qquad(i+j<n).\label{jac}
\end{align}
The central extension $N/N_{n+1}\to N/N_n$ gives the solution
$C(i)=n-2i$. Its inflation to $N$ splits.

\begin{Lem}\label{drop}
For $n\ge4$, if $C(i)$ is a multiple of $n-2i$, then the inflated
class is in $V_{n-1}$. In particular
$\dim(V_n/V_{n-1})$ is at most the dimension of the solution space
of \eqref{alt}--\eqref{jac} modulo this line.
\end{Lem}
\begin{proof}
Subtract the indicated multiple of the canonical extension to make
$C=0$. Now every commutator with $i+j\ge n$ is trivial, so
$E_{n-1}$ is central. Choose $i+j=n-1$ with $j-i\ne0$ in $\Fp$,
possible by \eqref{basic}. For corresponding representatives $x,y$,
$[x,y]$ spans $E_{n-1}/Z$ and $[x,y]^p=[x,y^p]=1$,
since $y^p\in E_{j+1}$. Quotienting out its order-$p$ span gives an
admissible extension at $n-1$. Its pullback recovers the original
extension after subtraction, by the two projections into the fibre product.
For the last assertion apply the argument to the kernel of the linear
map from admissible classes at $n$ to solutions modulo the line.
\end{proof}

At $n=3$ the image has dimension at most two. Indeed the elementary
abelian group $N/N_3$ of rank two has three extension parameters,
the two generator powers and their commutator. The canonical extension
$N/N_4$ has nonzero commutator and inflates to zero.

\subsection{The homogeneous calculation}
For $n\ge5$, $C(1)$ and $C(2)$ determine all entries by
\eqref{jac}, using $(1,s-1)$ or $(2,s-2)$ for $C(s)$.
For $s=3$ the first pair suffices. For $n=4$ alternation alone
leaves just the canonical line. For $n\ge6$, the two expressions for
$C(5)$ from $(1,4)$ and $(2,3)$, after using $(1,2)$ and $(1,3)$,
have difference
\[
 -\frac{n(n-7)}6\big((n-2)C(2)-(n-4)C(1)\big).
\]
Thus only $n\equiv0,7\pmod p$ can give extra solutions in this range.
Suppose $n>7$, $n\equiv7\pmod p$, $p\ne7$.
If there is an extra solution, normalise by adding a canonical solution
and scaling. For $p\ne5$ we can take $(C(1),C(2))=(0,1)$, giving
$(C(3),C(4),C(5))=(-3,3,-1)$. The pairs $(2,5),(3,4)$ then give
$C(7)=-7/3$ and $C(7)=21$, impossible. For $p=5$ use $(1,0)$
instead, giving $(-3,3,0)$ and the incompatible values $0,21$ modulo $5$.
If $p\mid n$ then $i$ and $i^3-i$ satisfy \eqref{alt}--\eqref{jac}
by expansion and are independent at $i=1,2$. We have proved the following.
\begin{Lem}\label{homogeneous}
For $p\ge5$, $n\ge4$, only $n=5,7$ and multiples of $p$
can contribute to $V_n/V_{n-1}$, each by at most one dimension.
For $n=pm$ the last commutators have the form
\begin{equation}\label{cubic}
 C(i)=Ai+B(i^3-i).
\end{equation}
The condition $B=0$ suffices to descend to $V_{n-1}$.
\end{Lem}

\section{\texorpdfstring{Eliminating the higher multiples of $p$}{Eliminating the higher multiples of p}}

\subsection{\texorpdfstring{Eliminating weights \(pm\) with \(p\nmid m\)}{Weights pm with p not dividing m}}
\label{subsec:upper-prime-to-p}

Suppose that \(p\geq 5\), \(n=pm\), \(m\geq 2\) and \(p\nmid m\).
We prove that \(B=0\) in the top commutator formula
\[
  [\widetilde e_i,\widetilde e_{n-i}]=Ai+B(i^3-i)
\]
except possibly for \((p,m)=(5,2),(5,3),(7,2)\).
Here we use the filtration property \([E_i,E_j]=1\) for \(i+j>n\).
The key point is that conjugation acts on the space of relations
among Lie brackets in a sufficiently deep subgroup.

\subsubsection*{A conjugation-invariant functional.}
Put \(a=m+1\) and \(S=n-p\).
Since \(pa>n\), the group \(E_a\) has nilpotency class less than \(p\).
By the Lazard correspondence its logarithm is a central extension
of the Lie algebra
\[
 L=\log(N_a/N_n)=\bigoplus_{i=a}^{n-1}\mathbb F_p e_i,
 \qquad e_i=t^{i+1}\frac{d}{dt},\qquad
 [e_i,e_j]=(j-i)e_{i+j},
\]
where \(e_r=0\) for \(r\geq n\).
Indeed, on \(\mathbb F_p[t]/(t^{n+1})\) the endomorphisms increasing
degree by at least \(a\) and killing constants form an associative
algebra whose \(p\)-th power is zero.
Exponentiation of any of the indicated derivations in this algebra
gives a substitution by the Leibniz rule. The exponential is injective,
and both the space of derivations and the group of substitutions
congruent to \(t\) modulo \(t^{a+1}\) have order \(p^{n-a}\).
The truncated Baker--Campbell--Hausdorff formula in this associative
algebra thus identifies the stated Lie algebra with the logarithm.
Conjugation by the substitution operator associated with \(\sigma\in N\)
therefore acts on \(L\) by
\[
 \sigma^*\left(f(t)\frac{d}{dt}\right)
   =\frac{f(\sigma(t))}{\sigma'(t)}\frac{d}{dt}.
\]

For \(u,v\in L\) take any lifts to \(\log E_a\) and put
\[
 \mathcal C(u\wedge v)=[\widetilde u,\widetilde v]\in\log E_a.
\]
This gives an \(\mathbb F_p\)-linear map from
\(\bigwedge^2 L\) into the additive \(p\)-torsion of \(\log E_a\).
Indeed the bracket is biadditive and independent of the lifts, and
\(p\widetilde u\) is central. This argument allows \(\log E_a\) to
have elements of order \(p^2\).
Call \(z\in\bigwedge^2 L\) a cycle if its image in \(L\) under the bracket
is zero. For a cycle, \(\mathcal C(z)\) belongs to the central kernel, so
functoriality of the Lazard correspondence gives
\begin{equation}
 \mathcal C(\sigma^*z)=\mathcal C(z)\qquad(\sigma\in N).
 \label{eq:upper-invariance}
\end{equation}
On a pair of weight \(i+j\geq n\) the logarithmic bracket equals the
group commutator under the identification of the central kernel with
\(\mathbb F_p\), since the lifts generate a group of class at most two.
In particular \(\mathcal C\) vanishes above weight \(n\), and at weight \(n\)
it is given by the displayed top commutator formula.

\subsubsection*{Two conjugations.}
For \(k=1,2\) let \(D_k\) act on \(\bigwedge^2 L\) by the derivation
induced by \(e_i\mapsto (i-k)e_{i+k}\).
Consider cycles \(z_1,z_2\) homogeneous of respective weights
\(S,S-1\) such that
\begin{equation}
 D_1 z_1 + D_2 z_2=0.
 \label{eq:upper-cancellation}
\end{equation}
For \(b\in\mathbb F_p\), pullback by \(\tau_b=t(1+bt^2)\)
on \(e_i\) has linear term \(b(i-2)e_{i+2}\), and its term of
degree \(r\) in \(b\) has weight \(i+2r\).
Thus \(\mathcal C(\tau_b^*z_2-z_2)\) is a polynomial vanishing on
\(\mathbb F_p\) of degree at most \((p+1)/2<p\).
Its linear coefficient is zero, giving
\[
 \mathcal C(D_2 z_2)=\mathcal C(D_1 z_1)=0.
\]
Next use \(\sigma_b=t/(1-bt)\), for which
\[
 \sigma_b^* e_i=t^{i+1}(1-bt)^{1-i}\frac{d}{dt}.
\]
Now \(\mathcal C(\sigma_b^* z_1-z_1)\) vanishes on \(\mathbb F_p\)
and has degree at most \(p\). Its linear coefficient is
\(\mathcal C(D_1 z_1)=0\), so its coefficient of \(b^p\) must also vanish,
as the polynomial is divisible by \(b^p-b\).

Write \(z_1=\sum_i\beta_i e_i\wedge e_{S-i}\).
The coefficient of \(b^p\) comes from weight \(n\).
The linear part \(Ai\) in the top commutator formula contributes zero.
Indeed, before truncating the vector fields, the bracket of
\(z_1\) is zero since \(S<n\). Its pullback therefore also has zero bracket,
as a formal identity with \(b\) indeterminate.
At weight \(n\) this bracket has coefficients \(n-2i=-2i\).
Truncation of either factor does not affect the computation in this weight.

For the cubic part, the coefficient of \(t^{n-1}\) in \(f'''g\)
on a pair \(f\frac{d}{dt},g\frac{d}{dt}\) gives the bilinear form
with values \(i^3-i\) on \((e_i,e_{n-i})\) and zero in other weights.
Writing \(f_i=t^{i+1}(1-bt)^{1-i}\), differentiation gives
\[
 f_i''' f_{S-i}=(i^3-i)t^{S-1}(1-bt)^{-S-1}.
\]
The coefficient of \((bt)^p\) in the last factor is \(m\), since
\[
 (1-bt)^{-S-1}=(1-bt)^{-1}(1-b^pt^p)^{-(m-1)}.
\]
Consequently the vanishing of the coefficient of \(b^p\) yields
\begin{equation}
 0=mB\sum_i\beta_i(i^3-i)=mB\sum_i\beta_i i^3,
 \label{eq:upper-cubic}
\end{equation}
where the second equality uses the cycle condition
\(\sum_i\beta_i(S-2i)=0\).

\subsubsection*{Explicit cycles.}
Put \(v_{k,i}=e_i\wedge e_{S+1-k-i}\) and
\(w_i=e_i\wedge e_{S+1-i}\).
For direct verification of the cycles and \eqref{eq:upper-cancellation},
the relevant formulas are
\[
 [e_i,e_{S+1-k-i}]=(1-k-2i)e_{S+1-k},\qquad
 D_k v_{k,i}=(i-k)w_{i+k}+(1-i-2k)w_i .
\]
We give the coefficients as integers reduced modulo \(p\).
Substitution in the two displayed formulas gives zero for both brackets
and for \(D_1z_1+D_2z_2\) in each case.

\begin{itemize}
\item If \(p\geq 7\) and \(m\geq 3\), take \(I=p\lceil m/p\rceil\).
Then \(I+1\geq a\) and \(S-I-3\geq a\).
The latter follows from \(I\leq m+p-1\) when \(m\geq4\),
and directly from \(I=p\) when \(m=3\).
Use
\[
 z_1=10v_{1,I+1}-5v_{1,I+2},\qquad
 z_2=-5v_{2,I+1}+3v_{2,I+2}.
\]
Here \(\sum_i\beta_i i^3=-30\) in \(\mathbb F_p\).

\item If \(p\geq 11\) and \(m=2\), then \(S=p\) and \(a=3\).
Use
\[
 \begin{aligned}
 z_1&=-315v_{1,3}+308v_{1,4}+29v_{1,5}-72v_{1,6},\\
 z_2&=210v_{2,3}-310v_{2,4}+120v_{2,5}.
 \end{aligned}
\]
Here \(\sum_i\beta_i i^3=-720\) in \(\mathbb F_p\).

\item If \(p=5\) and \(m\geq4\), take \(I=5\lceil (m+1)/5\rceil\).
Then \(I\geq a\) and \(S-I-4\geq a\), using \(I\leq m+5\) for
\(m\geq5\) and \(I=5\) for \(m=4\).
Use
\[
 \begin{aligned}
 z_1&=3v_{1,I}+4v_{1,I+2}+3v_{1,I+4},\\
 z_2&=4v_{2,I}+3v_{2,I+1}+v_{2,I+3}.
 \end{aligned}
\]
Here \(\sum_i\beta_i i^3=4\) in \(\mathbb F_5\).
\end{itemize}
In each case the cubic sum is nonzero, so \eqref{eq:upper-cubic}
and \(p\nmid m\) give \(B=0\).

\subsection{\texorpdfstring{Eliminating weights $pm$ with $p\mid m$}{Weights pm with p dividing m}}
Suppose $p\ge5$, $m=pM$ with $M\ge1$, and $n=pm$. Again we
prove that $B=0$ in \eqref{cubic}.

\subsubsection*{A power bound.}
We have $[E_m,E_m]\subseteq E_{2m+1}$ because $E_m/E_{m+1}$
is cyclic. Hence $\gamma_p(E_m)\subseteq E_{pm+1}=1$.
In $\log E_m$ every multiple by $p$ belongs to $Z$ by \eqref{basic},
so every bracket is killed by $p$. By the Baker--Campbell--Hausdorff
formula, $x\mapsto x^p$ is therefore a homomorphism from $E_m$ to $Z$.
It is invariant under conjugation by $E$, so it kills $[E,E_m]$.
This subgroup maps onto $N_{m+1}/N_n$ by \eqref{tail}, since $p\mid m$.
The homomorphism also kills $Z$, whence
\begin{equation}\label{deep}
 E_{m+1}^{\,p}=1.
\end{equation}

\subsubsection*{Two filtrations by matrix congruences.}
Fix $r=1$ or $2$, and put $x=t^p$, $y=t^r$.
We use Ershov's group $Q^1(1,r)$ from \cite[\S4]{Ershov}.
Write $Q_j$, $j\ge1$, for the series $g$ such that
\[
 g(t)^r=\frac{a(x)y+b(x)}{c(x)y+d(x)},\qquad
 M_g=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in
 \mathrm{SL}_2(\Fp[[x]]),\qquad M_g\equiv I\pmod{x^j}.
\]
The root with leading coefficient one is unique. So is the matrix,
since $1,y,y^2$ are independent over $\Fp((x))$ and the determinant
and constant term fix its scalar. Thus $Q_j\subseteq N_{pj-r}$.
Treating $y$ as a formal variable for matrix expansion, the coefficient
of $x^j$ in the fractional transformation minus $y$
identifies $Q_j/Q_{j+1}$ with
\[
 \mathfrak s=\langle u=\partial_y,\ h=-2y\partial_y,\ v=-y^2\partial_y\rangle
 \simeq\mathfrak{sl}_2(\Fp).
\]
Here $[h,u]=2u$, $[h,v]=-2v$ and $[u,v]=h$.
All three terms occur by using elementary and diagonal matrices.
Their respective leading terms for the original depth filtration are
\[
 r^{-1}e_{pj-r},\qquad -2r^{-1}e_{pj},\qquad -r^{-1}e_{pj+r}.
\]
The strict inequality $2r<p$ ensures that the next matrix level does
not affect any of these terms.

We recall directly why this filtration has the usual restricted brackets
and powers on $\mathfrak s$. Write $\sigma_g$ for substitution
$x\mapsto g(t)^p$ on $\Fp[[x]]$. Composition gives
$M_{fg}=\sigma_f(M_g) M_f$, so the congruence conditions define subgroups
and $T_g=M_g^{\mathsf T}\sigma_g$ is a representation on $\Fp[[x]]^2$.
For $g\in Q_j$, the operator $\sigma_g-1$ raises $x$-order by at
least $pj-r\ge j+1$. Thus if $M_g=I+x^j A+O(x^{j+1})$, the
degree-$j$ part of $T_g-1$ is multiplication by $x^j A^{\mathsf T}$.
Conversely, testing on the two constant vectors detects the matrix
congruence. Taking commutators and using $T_g^p-1=(T_g-1)^p$
proves $[Q_i,Q_j]\subseteq Q_{i+j}$ and $Q_j^p\subseteq Q_{pj}$
with the indicated operations on coefficients. Explicitly,
\[
 A=\begin{pmatrix}a_0&b_0\\ c_0&-a_0\end{pmatrix}
 \quad\longmapsto\quad
 (b_0+2a_0 y-c_0 y^2)\partial_y
\]
takes the bracket corresponding to the transposed matrices to the
vector field bracket, with $u^{[p]}=v^{[p]}=0$ and $h^{[p]}=h$.

\subsubsection*{The degree-$p$ bracket.}

Form the fibre product
\[
 R= E\times_{N/N_n}(Q_M/Q_{pM+1}).
\]
This is defined since $p(pM+1)-r>n$. For $1\leq i\leq p$ let $R_i$
be the preimage in $R$ of $Q_{iM}/Q_{pM+1}$, and set $R_{p+1}=1$.
Write $Z=\ker(E\to N/N_n)=\mathbb F_p$. We identify $Z$ with the
kernel of the second projection on $R$.
Then $[R_i,R_j]\subseteq R_{i+j}$, with terms beyond $p$ understood
to be trivial. Indeed, for $i+j>p$ the first projection of the bracket
is trivial since $(p+1)m-2r>n$, and the second projection is trivial
by the $Q$-filtration. Also $R_1^p\subseteq R_p$ and $R_i^p=1$ for
$i\geq2$. The second assertion follows from $2m-r\geq m+2$, \eqref{deep}, and the restricted filtration on $Q^1(1,r)$.
Thus the graded Lie algebra of $R$ is restricted and its degree-$p$
term $D=R_p$ is a central elementary abelian group fitting into
\[
 0\longrightarrow Z\longrightarrow D\longrightarrow\mathfrak s
 \longrightarrow0.
\]

For $i+j=p$ the bracket in $D$ depends only on the images of its inputs
in $Q_{iM}/Q_{iM+1}$ and $Q_{jM}/Q_{jM+1}$. Changing one input by
one more $Q$-level gives depth sum at least $n+p-2r>n$ in $E$, and
the bracket vanishes also in the second projection. Write the
resulting bilinear pairing as $b_i(X,Y)$, $X,Y\in\mathfrak s$.
For $i+j<p$ the bracket followed by projection to the first $Q$-level
of degree $i+j$ is just $[X,Y]$. Consequently, by alternation and Jacobi,
\begin{align*}
 b_i(X,Y)&=-b_{p-i}(Y,X),\\
 b_{i+j}([X,Y],W)
 &=b_i(X,[Y,W])-b_j(Y,[X,W])\qquad(i,j>0,\ i+j<p).
\end{align*}
Moreover $b_i(h,h)=0$ since its second projection is zero and its
first projection is a multiple of $C(im)=0$.

We claim that $b_i(X,Y)=\psi([X,Y])$ for a single linear section
$\psi\colon\mathfrak s\to D$.  Substituting $(h,u,v)$ into the
Jacobi identity above gives $b_{i+j}(u,v)=b_j(u,v)$.
Substituting $(h,u,u)$ gives $b_{i+j}(u,u)=-b_j(u,u)$, forcing these
values to vanish by considering indices $1,2,3$. Substituting
$(h,u,h)$ gives $b_{i+j}(u,h)=-b_i(h,u)$, so $b_k(h,u)=b_i(h,u)$
whenever $k+i<p$. Finally $(u,v,u)$ with $i=j=1$ gives
$b_2(h,u)=b_{p-1}(h,u)$. Interchanging $u,v$ and replacing $h$
by $-h$ gives the corresponding statements for $v$. Thus all $b_i$
are the same alternating map, and the claim follows since
$\bigwedge^2\mathfrak s\to\mathfrak s$ is an isomorphism and the
second projection of $b_i(X,Y)$ is $[X,Y]$.

\subsubsection*{Comparing powers.} The restricted power in degree one factors through
$Q_M/Q_{M+1}=\mathfrak s$, giving a map $P\colon\mathfrak s\to D$.
Indeed the preimage of $Q_{M+1}$ has trivial $p$-th powers in both
projections, since $m+p-r\geq m+2$. Every bracket of length $p$
involving such an input vanishes by the factorisation of the
top bracket just proved. The restricted power addition formula
therefore proves the asserted factorisation. The same formula shows that
\[
 L(X)=P(X)-\psi(X^{[p]})\in Z
\]
is $\mathbb F_p$-linear, since each bracket of length $p$ on degree-one
inputs is $\psi$ of the corresponding bracket in $\mathfrak s$.

The substitution $g_k$ defined by $y\mapsto y/(1+ky)$, for
$k\in\mathbb F_p$, normalises every $Q_j$. Indeed, its matrix
$D_k=\left(\begin{smallmatrix}1&0\\ k&1\end{smallmatrix}\right)$
is constant, so the composition rule sends $M_f$ for $f\in Q_j$
to $D_k^{-1}\sigma_{g_k}(M_f)D_k$ under $f\mapsto g_k f g_k^{-1}$.
This conjugation on the second factor, paired with conjugation by
any lift of $g_k$ on the first, acts on $R$ and fixes $Z$ pointwise. On $Q_M/Q_{M+1}$ this action sends $u$ to
$u-kh-k^2v$ (or replace $k$ by $-k$ for the inverse conjugation).
Indeed $x$ is unchanged modulo $x^2$, and the pullback of $\partial_y$
is $(1+ky)^2\partial_y$. Since $u^{[p]}=0$, the entire orbit has
zero restricted power in $\mathfrak s$. Therefore on this orbit $P$ is $Z$-valued
and constant, by equivariance of taking powers. It follows that
$L(u-kh-k^2v)=L(u)$ for all $k$, whence $L(h)=0$.
As $h^{[p]}=h$, we have $P(h)=\psi(h)=b_1(u,v)$.

Now $H(t)=t(1+t^m)$ represents $-rh/2$ in $Q_M/Q_{M+1}$ for either
choice of $r$, since $H(t)^r=y(1+x^M)^r$ is a diagonal action.  Write $z\in Z$ for the $p$-th power of any lift
of $H$ to $E$ (it belongs to $Z$ by depth). Projecting the identity
$P(h)=b_1(u,v)$ to $E$ gives
\[
 -\frac{2}{r}z=-\frac{1}{r^2}C(m-r)
   =\frac{1}{r}\bigl(A+B(r^2-1)\bigr).
\]
Here $H^a$ represents $h$ whenever the integer $a$ satisfies
$a\equiv-2/r\pmod p$. In the bracket $b_1(u,v)$ the two inputs
have depths $m-r$ and $(p-1)m+r$ and coefficients $1/r$ and $-1/r$. Comparing $r=1$ and $r=2$
gives $3B=0$, as required.

\section{\texorpdfstring{Consequences for $p\ge5$}{Consequences for p at least 5}}

\subsection{Inflation from one finite quotient}
For $p\ge11$ all successive quotients of the filtration $V_n$
are zero after $V_p$. The only possible increases after $V_3$
are in weights $5,7,p$, each by at most one. Therefore
\[
 \dim H^2(N)\le2+1+1+1=5.
\]
For $p=5,7$, respectively, the preceding arguments show that $V_{15}$
and $V_{14}$ already equal $H^2(N)$. In particular, inflation from
$N/N_{16}$ at $p=5$ and from $N/N_{15}$ at $p=7$ is surjective.
We have passed to a quotient one layer larger in each case, which
preserves surjectivity by functoriality of inflation.

For later use write $Q(b)=N/N_{b+1}$, $b\ge2$. For every odd prime,
\begin{equation}\label{inflationdim}
 \dim\ker\big(H^2(Q(b))\longrightarrow H^2(N)\big)=1+\mathbf 1_{p\mid b}.
\end{equation}
Indeed $H^1(Q(b))\to H^1(N)$ is bijective, so by the five-term sequence
the kernel is dual to $N_{b+1}/([N,N_{b+1}]N_{b+1}^p)$.
Now use \eqref{basic} and \eqref{tail}.

\subsection{\texorpdfstring{Six classes on $N/N_p$ for $p\ge11$}{Six classes on the depth p quotient for p at least 11}}
Let $Q=N/N_p$. Its logarithm is the Lie algebra $L$ with basis
$e_1,\dots,e_{p-1}$ and Witt bracket truncated in weights $\ge p$.
This follows by the same operator argument as in
\S\ref{subsec:upper-prime-to-p} with $a=1$ and $n=p$.
The algebra has class at most $p-2$, since the second lower central term
starts in degree three. Thus central extensions of $L$ by a one-dimensional
space have class at most $p-1$, so the Lazard correspondence applies to them.

Define four alternating Lie cocycles by the entries below, extending
by antisymmetry and setting all other entries to zero.
\begin{align*}
 c_5(e_2,e_3)&=1,\\
 c_7(e_2,e_5)&=1,\qquad c_7(e_3,e_4)=-3,\\
 c_{p,1}(e_i,e_{p-i})&=i,\qquad
 c_{p,3}(e_i,e_{p-i})=i^3-i .
\end{align*}
For weight five there is no triple of distinct positive indices
of that sum. In weight seven the sole such triple up to order is
$(1,2,4)$, giving $-3+3=0$. For the last two forms the cocycle
identity is \eqref{jac}. These forms are independent modulo
coboundaries. Indeed a coboundary in weights five and seven is
determined by its value at $(1,4)$ and $(1,6)$, respectively, and
every coboundary in weight $p$ vanishes. In the last weight the
values at $i=1,2$ distinguish the two forms.

Exponentiating gives four independent classes in $H^2(Q)$.
To see this explicitly, the correspondence preserves products, fibre
products and central quotients, so preserves Baer sums, and a group splitting
would give a Lie splitting. All four extensions have exponent $p$
and thus split over each cyclic subgroup of order $p$.
Two more classes are obtained by pulling back
$\mathbb Z/p^2\to\mathbb Z/p$ along the two coordinate characters
of $Q^{\mathrm{ab}}$. Restriction to the cyclic groups generated by
$\exp e_1$ and $\exp e_2$ shows they are independent modulo the four
previous classes. Hence $\dim H^2(Q)\ge6$. Taking $b=p-1$ in
\eqref{inflationdim} proves $\dim H^2(N)\ge5$, as required.

\section{A finite reduction in characteristic three}
\label{sec:three}

We reset the notation for this section. Here $N=\mathcal N(\mathbb F_3)$ and $N_i$ consists of the series
$t+O(t^{i+1})$. Within this section we use $fg=f\circ g$ to simplify
the conjugation formulas. Inversion identifies this convention with
the opposite convention and preserves every $N_i$. We put
$[x,y]=x^{-1}y^{-1}xy$ and $x^y=y^{-1}xy$.

We prove that inflation
\begin{equation}\label{eq:threeinflation}
 H^2(N/N_{38},\mathbb F_3)\longrightarrow H^2_{\rm cts}(N,\mathbb F_3)
\end{equation}
is surjective. The argument adapts the method of Ershov \cite[\S4]{Ershov}.
The key to the small cutoff is that the full group acts on the
index-three subgroup $U=N_2$. This allows us to compare two
conjugations, one of them by an element outside $U$.

\subsection{The possible obstruction in the last layer}

Write $U_i=N_{3i-1}$ for $i\geq1$. Representatives of a basis of
$U_i/U_{i+1}$ are
\[
 E_i=t+t^{3i},\qquad F_i=\frac{t}{1+t^{3i+1}},\qquad
 H_i=\frac{t}{1-2t^{3i}} .
\]
We have $[U_i,U_j]\subseteq U_{i+j}$, and, denoting the corresponding
classes by lower-case letters, the brackets are
\begin{equation}\label{eq:threesl}
 [e_i,f_j]=h_{i+j},\qquad [h_i,e_j]=2e_{i+j},\qquad
 [h_i,f_j]=-2f_{i+j},
\end{equation}
with all same-letter brackets zero. Indeed, for $u=t+O(t^{3i})$
write $u=t+a$ and similarly $v=t+b$ with $b=O(t^{3j})$.
Modulo $t^{3(i+j)+3}$ the difference $u\circ v-v\circ u$ is
$a'b-b'a$. Terms quadratic in the increment can only arise from
exponents at least $3i+2$ or $3j+2$, and terms of order at least
three in the increment are also negligible. The difference starts in
degree at least $3(i+j)$, so applying $(v\circ u)^{-1}$ preserves it
to the stated precision. This gives the formulas directly.
Since the brackets span each successive layer, successive approximation
gives $[U_i,U]=U_{i+1}$, with closed commutator subgroups throughout.
Thus $U_i=\gamma_i U$. Also $U_i^3\subseteq U_{3i}$.
Indeed the substitution operator $T_u:f\mapsto f(u)$ satisfies
$(T_u-1)^3=T_{u^3}-1$. The first difference of $t$ has order
at least $3i$, and each further difference sends a series of order
at least $3j$ to one of order at least $3j+3i$, by the binomial theorem.

Consider any central extension
\[
 1\longrightarrow K\longrightarrow \widetilde N
 \stackrel{\pi}{\longrightarrow} N\longrightarrow 1,
 \qquad K\simeq\mathbb F_3.
\]
The extension is a pro-$3$ group, as both the kernel and the quotient
are pro-$3$ groups. Let $G=\pi^{-1}(U)$ and $G_i=\gamma_i G$. We claim $K\cap G_{13}=1$.
Otherwise, there is a largest $n\geq13$ with $K\subseteq G_n$,
since the lower central series of a pro-$3$ group has trivial
intersection, as seen on every finite quotient. Work modulo $G_{n+1}$ and $U_{n+1}$ from now on.
For $i\leq n$ we have $G_i=\pi^{-1}(U_i)$ inside the resulting
quotients. Thus the lower central Lie ring of $G$ agrees with that of
$U$ below degree $n$, and its last layer has an extra dimension.
Indeed $G_n=[G_{n-1},G]$ has exponent three by bilinearity of the
graded bracket. We use the same capital letters for arbitrary lifts of
the displayed series and lower-case letters for their graded images
below degree $n$.

We give the short Jacobi calculation in degree $n$.
For $1\leq i<n$ put
\[
 A_i=[e_i,f_{n-i}],\qquad B_i=[h_i,h_{n-i}],\qquad
 C_i=[e_i,e_{n-i}].
\]
For positive $a,b,c$ summing to $n$, Jacobi on $h_a,e_b,e_c$
gives $C_b=C_c$. Taking $b=1$ shows that $C_1,\ldots,C_{n-2}$
coincide, so $C_{n-2}=-C_2$ forces all $C_i$ to vanish. The same applies to
$[f_i,f_{n-i}]$. If $D_i=[h_i,e_{n-i}]$, Jacobi on $e_a,f_b,e_c$
gives $D_{a+b}=D_{b+c}$, so $D_2,\dots,D_{n-1}$ coincide.
Jacobi on $h_1,h_2,e_{n-3}$ yields $D_1=D_2$. The same holds with
$f$ in place of $e$. Finally Jacobi on $h_a,e_b,f_c$ gives
\begin{equation}\label{eq:threejac}
  2(A_{a+b}-A_b)=B_a .
\end{equation}
In particular $A_i=A_1+(i-1)B_1/2$ and $B_i=iB_1$,
the latter first for $i\leq n-2$ and then using
$B_{n-2}=-B_2$ to obtain $nB_1=0$.
Since $G_n$ is spanned by brackets and has dimension four,
we must have $B_1\neq0$ and $n=3M$ for an integer $M\geq5$.

\subsection{Two elementary identities in the extension}

First,
\begin{equation}\label{eq:threepower}
  G_{M+1}^{\,3}=1 .
\end{equation}
We know $G_M^3\subseteq G_n$ from $U_M^3\subseteq U_{3M}$.
Proceed downwards from $i=n$ to $i=M+1$. For $x\in G_{i-1}$ and
$y\in G$, set $c=[x,y]$. As $[[c,x],x]=1$ and
$[c,x]^3=1$ by induction,
\[
 1=[x^3,y]=c^{x^2}c^xc=c^3.
\]
The subgroup $G_i$ has class at most two and its commutator
subgroup has exponent dividing three by induction. Hence cubing is
multiplicative there, which proves the assertion on its generators
and therefore on $G_i$.

Next we will need
\begin{equation}\label{eq:threeee}
 [E_{M-1},E_{2M-1}]=1 .
\end{equation}
For $a\geq M-2$, $b\geq 2M-2$ the commutator $[E_a,E_b]$ is
central in $G$. In $U$ it lies in $U_{\min(a+3b-1,b+3a-1)}$
by the binomial theorem, and $5M-9\geq n$.
Write $P(a,b)$ for its image in $G_n$, additively.
It vanishes when $a+b\geq n$ by the calculation of $C_a$ above and
the lower central filtration.

For $s=\pm1$ let $T_s=t/(1-2s t^3)$. For $u\geq M-2$ we have
\begin{equation}\label{eq:threeconjH}
 E_u^{T_s}\equiv E_u E_{u+1}^{-2s} E_{u+3}^{2su}E_{u+4}^{-4u}
                 \pmod{U_{u+5}} .
\end{equation}
Indeed the series on the left equals
\[
 t+t^{3u}(1-2s t^3)^{1-3u}+O(t^{9u}).
\]
The inverse of $T_s$ is $t$ times a series in $t^3$,
so its Taylor expansion in the increment has no quadratic term.
Expanding the displayed expression and using $u\geq3$ gives
\eqref{eq:threeconjH}, since composition of these $E$-terms adds
their increments to the required precision.

Set $a=M-2$ and $b=2M-2$, so $a+b=n-4$. Conjugating
$[E_a,E_b]$ by a lift of $T_s$ fixes it. The error subgroups in
\eqref{eq:threeconjH} pair trivially with the other argument, since
the indices sum to $n+1$. All remaining commutators are central.
Adding the equations for $s=1,-1$ cancels all terms linear in $s$.
The only term quadratic in $s$ of weight below $n$ is
$4s^2P(a+1,b+1)$. The terms independent of $s$ involving
an increment by four are already of weight at least $n$. Since $P(i,j)=0$ for $i+j\geq n$ in this range,
we obtain $8P(a+1,b+1)=0$. This proves \eqref{eq:threeee}.

\subsection{Comparing conjugations}

Let $D=G_{M-1}$. It has class at most three because $4(M-1)>n$,
and $[D,D]$ has exponent dividing three by \eqref{eq:threepower}.
For $v,w\in D$ collection gives
\begin{equation}\label{eq:threecube}
 (vw)^3=v^3w^3[v,[v,w]][w,[w,v]] .
\end{equation}
For instance with $c=[w,v]$ the correction before using the
exponent condition is $c^3[c,v][c,w]^5$. Thus cubing factors
through $D/[D,D]$, since $(vc)^3=v^3$ for $c\in[D,D]$, and the triple commutators are trilinear there.

Fix $k=0$ or $1$, and put
\[
 X=E_{M-k},\qquad Y=F_{M+k},\qquad Z=H_M,\qquad
 S_s=\frac{t}{1+s t^{3k+1}}\quad(s=\pm1).
\]
We have $X^3\in K$ in our quotient. Indeed for $u=M-k$,
$E_u^3=t+O(t^{21u-6})$ as a series. To see the cancellation, set
$d=3u$, $v=t^d$ and expand $(t+\lambda v)^d$ through the term
linear in $(v/t)^3$. In the third iterate the two corrections for
$\lambda=1,2$ cancel, leaving order at least $d+6(d-1)$.
This is at least $3(n+1)$ for $M\geq5$.

Conjugation by any lift of $S_s$ therefore fixes $X^3$, including
when $k=0$ and $S_s$ lies outside $U$. In the group of series we have
\[
 E_{M-k}^{S_s}\equiv E_{M-k}\, H_M^s\, F_{M+k}^{-1}
                   \pmod {U_{M+2k+1}}.
\]
Indeed, with $d=3(M-k)$, the left side equals
$t+t^d(1+s t^{3k+1})^{2-d}+O(t^{2d})$ by differentiation of
the inverse. Since $3\mid d$, the factor $(1+s t^{3k+1})^{-d}$ is one
modulo $t^{3(3k+1)}$. Thus the first three terms of the increment have coefficients
$1,2s,1$ at exponents $d,d+3k+1,d+2(3k+1)$, and the cutoff is
$d+3(3k+1)\leq2d$. The same expansion holds for the right side, since the leading increments
of $H_M^s$ and $F_{M+k}^{-1}$ are $2s t^{3M+1}$ and
$t^{3(M+k)+2}$ and all higher and mixed terms have order at least $2d$.

In $G$ the error belongs to $G_{M+2k+1}$, so its cube and all triple
commutators involving it and two elements of $G_{M-k}$ vanish.
With $W=XY^{-1}$, formula \eqref{eq:threecube} now gives
\[
 X^3=(W Z^s)^3
     =W^3 Z^{3s}[W,[W,Z]]^s[Z,[Z,W]] .
\]
Comparing the two signs, and using that we are in a finite
$3$-group, we conclude
\begin{equation}\label{eq:threetriple}
 Z^3[W,[W,Z]]=1.
\end{equation}

To evaluate this identity, first note
$[X,[X,Z]]=1$. At $k=0$ this follows from $C_M=0$. At $k=1$,
\[
 [E_{M-1},H_M]\equiv E_{2M-1}^{-2}\pmod{G_{2M+2}} .
\]
This follows from the same expansion as \eqref{eq:threeconjH},
replacing $t^3$ in the denominator by $t^{3M}$ and using $u=M-1$, since $9(M-1)\geq3(2M+2)$.
Apply \eqref{eq:threeee}. Also $[Y,[Y,Z]]=1$ by degree for $k=1$
and by the vanishing of the same-letter bracket for $k=0$.
The two mixed triple commutators have weight exactly $n$. Hence,
writing $V$ for $Z^3$ in the additive group $G_n$,
\eqref{eq:threetriple} becomes
\[
 0=V-[e_{M-k},[f_{M+k},h_M]]-[f_{M+k},[e_{M-k},h_M]]
   =V-2A_{M-k}-2A_{2M-k}.
\]
Subtracting the two equations for $k=0,1$ gives $2B_1=0$ by
\eqref{eq:threejac}. This contradicts $B_1\ne0$.

Returning to the original extension, we have proved $K\cap G_{13}=1$.
The subgroup $G_{13}$ is normal in $\widetilde N$ because $G$ is
normal and $G_{13}$ is characteristic in $G$. It maps isomorphically
onto $U_{13}=N_{38}$. Quotienting by $G_{13}$ and pulling back along
$N\to N/N_{38}$ recovers the original extension. The classification
of continuous central extensions proves \eqref{eq:threeinflation}.

\section{The three finite calculations}\label{sec:finite}
The preceding arguments prove that inflation from $Q(b)=N/N_{b+1}$
is surjective for each pair $(p,b)$ in Table~\ref{table:ranks}.
We describe the calculation of $H^2(Q(b))$ precisely to make
the computer-assisted part reproducible. The program uses $fg=f\circ g$,
as in \S\ref{sec:three}.

\subsection{A triangular rewriting system}
Write $x_i=t+t^{i+1}$ for $1\le i\le b$, working modulo $t^{b+2}$.
Every element of $Q(b)$ has a unique normal word
$x_1^{d_1}\cdots x_b^{d_b}$ with $0\le d_i<p$. Indeed appending $x_i$
adds one to the coefficient of $t^{i+1}$ while leaving lower coefficients
unchanged. Denote the normal word of $w$ by $\nu(w)$. Use the rules
\[
 x_i^p\longrightarrow \nu(x_i^p),\qquad
 x_jx_i\longrightarrow \nu(x_jx_i)\quad(j>i).
\]
The right side of the first rule has only indices greater than $i$,
and the second has $x_i x_j$ followed by indices greater than $j$,
by \eqref{basic}. Give each rule a separate unknown additive correction
in a central copy of $\Fp$, so there are $d=b(b+1)/2$ unknowns.
A reduction acts on a word and an accumulated central coordinate.

For completeness, the process terminates even if arbitrary letter
deletions are allowed as extra moves for this termination argument.
Induct on the size of the alphabet. In an infinite reduction the number
of occurrences of the least letter would eventually be constant.
The gaps before, between and after these letters then contain only higher
letters. A swap with a least letter deletes the last letter of its preceding
gap and changes the next gap. The first gap eventually stabilises by
induction, including deletions. Thereafter the next does too, and so on.
This contradicts an infinite reduction.

For each overlap of two rules, first use one rule or the other, then
reduce fully on each side and equate the central coordinates. The
underlying normal words agree by uniqueness in $Q(b)$. The complete
list, with the two occurrences at either end of the displayed word, is
\[
 x_i^{2p-r}\ (1\le r<p),\quad
 x_j^p x_i,\quad x_jx_i^p\ (j>i),\quad
 x_k x_j x_i\ (k>j>i).
\]
These equations are necessary in any central extension with chosen
lifts. They are sufficient as well. Disjoint reductions commute, and the
equations join the two reductions in every overlapping case, also inside
any longer word. By termination and local confluence the resulting
normal form is unique (equivalently, induct on the reduction order).
To see that the resulting monoid is a group, proceed by descending
induction on $i$. The relation for $x_i^p$ makes $x_i^p$ a unit and hence
$x_i$ a unit. The monoid therefore gives an extension with kernel exactly
$\Fp$, since no two distinct central coordinates on an empty word can
be identified.

Consequently the solution space classifies extensions with specified
lifts, up to isomorphisms fixing those lifts and the two ends of the
extension. Changing the $b$ lifts gives translations by a linear
image of $\Fp^b$. Its kernel is the space of assignments to the
generators respecting the relations in $\Fp$, namely
$\operatorname{Hom}(Q(b),\Fp)$, of dimension two. Equivalently,
these are exactly the changes induced by automorphisms fixing the two
ends. Thus if the overlap matrix has rank $\rho$,
\[
 \dim H^2(Q(b))=d-\rho-(b-2).
\]

\subsection{Results}
The accompanying file \texttt{nottingham\_check.py} builds the right sides
by truncated substitution, collects the two branches of every overlap
and performs Gaussian elimination modulo $p$. In Python~3.8 or later,
with no additional packages, run
\begin{center}\texttt{python3 nottingham\_check.py}\end{center}
The last column uses \eqref{inflationdim}.
\begin{table}[ht]
\centering
\caption{Exact ranks of the overlap matrices and the resulting relation ranks.}
\label{table:ranks}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$p$ & $b$ & $d$ & $\rho$ & $\dim H^2(Q(b))$ & $\dim\ker(\mathrm{inf})$ &
$\dim H^2(N)$\\
\midrule
3&37&703&663&5&1&4\\
5&15&120&100&7&2&5\\
7&14&105&86&7&2&5\\
\bottomrule
\end{tabular}
\end{table}

Together with the argument for $p\ge11$ this proves
Theorem~\ref{thm:main}. The result concerns the minimum number of
defining relators. It leaves open the separate task of exhibiting a
particularly simple list of words on a prescribed generating pair.


\begin{thebibliography}{99}
\bibitem{Ershov}
M.~V. Ershov, \href{https://doi.org/10.1112/S0024610704006131}
{\emph{The Nottingham group is finitely presented}},
J. London Math. Soc. (2) \textbf{71} (2005), 362--378.
\bibitem{Lazard}
M. Lazard, \href{https://doi.org/10.24033/asens.1021}
{\emph{Sur les groupes nilpotents et les anneaux de Lie}},
Ann. Sci. \'Ecole Norm. Sup. (3) \textbf{71} (1954), 101--190.
\bibitem{LM}
C.~R. Leedham-Green and S. McKay,
\href{https://doi.org/10.1093/oso/9780198535485.001.0001}
{\emph{The Structure of Groups of Prime Power Order}},
London Math. Soc. Monographs, New Series 27, Oxford Univ. Press, 2002.
\end{thebibliography}
\end{document}